\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Positroid Components of Luce Permutations Along a Temperature Path},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Comp}{\operatorname{Comp}}

\title[Positroid components along a Luce temperature path]{Positroid Components of\\ Luce Permutations Along a Temperature Path}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
A Luce permutation with rates $e^{\beta a(i)}$ moves from the uniform
permutation at $\beta=0$ to a frozen one as $\beta\to\infty$. Read as a
decorated permutation, it indexes a positroid, whose connected components
are the blocks of the finest noncrossing partition coarser than its cycle
partition. The largest component stops covering almost all labels at
$\beta\asymp n/\log n$, far above the scale $\sqrt n$ at which the cycles
break up, and the constant depends on the arrangement. With the fast labels
first the threshold is $\beta\sim\kappa n/\log n$, where $\kappa\approx1.1524$
is the constant found by Cristali et al.\ for the first block of a
geometrically biased permutation. With the fast labels last it is twice
that, because the limiting process of macroscopic splits then comes from
pairs of clean cuts at symmetric positions, a clean cut at position $j$
meaning that the $j$ fastest labels finish first. The next
term in the probability $p(d)$ of a clean cut in the bulk, with $d=\beta/n$,
accounts for where the transition sits at moderate $n$. Inside the critical window
the splitting events converge to a Poisson process and the component sizes
to its spacings. We also study the gauge of Galashin's critical measurement map,
whose directions include shifts along the components of a crossing graph
that refines the positroid components. At $\beta=dn$ their number divided by
$n$ tends to a limit profile, equal to $p(d)^2$ with the fast labels last,
and it tends to zero whenever $\beta=o(n)$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\theta_1,\dots,\theta_n>0$ and let $T_1,\dots,T_n$ be independent with
$T_i\sim\Exp(\theta_i)$. We put $\sigma(i)=1+\#\{j:T_j<T_i\}$, the finishing
position of label $i$; its inverse, the finishing order, has the
Plackett--Luce law~\cite{Luce,Plackett}. Fix $\beta\ge0$ and set
$\theta_i=e^{\beta a(i)}$, with the two monotone arrangements
\[
\text{fast labels first: } a(i)=1-i/n,\qquad
\text{fast labels last: } a(i)=i/n .
\]
At $\beta=0$ the permutation is uniform. As $\beta$ grows it freezes, to
the identity when the fast labels come first and to the reversal
$i\mapsto n+1-i$ when they come last. With the exponential noise fixed the
log-rates move on a line in $\beta$; we call this one-parameter family the
\emph{temperature path}. Different statistics change at different scales
of $\beta$: total variation to uniform at $\beta\sim n^{-1/2}$ and the
excedances at $\beta\sim n$~\cite{TV}, the cycles at
$\beta\sim\sqrt n$~\cite{Cycles}, after following the Poisson--Dirichlet
law at fixed $\beta$~\cite{Long}, and the whole permutation at
$\beta=n\log n$~\cite{Cycles}. This note adds one more statistic and one
more scale.

\subsection{Positroid components}
A permutation of $[n]$, with each fixed point decorated as a loop or a
coloop, is a \emph{decorated permutation}, and decorated permutations index
the positroids of rank between $0$ and $n$ in Postnikov's
bijection~\cite{Postnikov}. Place $1,\dots,n$ around a circle. For a
permutation $\sigma$ let $\Comp(\sigma)$ denote the finest noncrossing
partition of the circle $[n]$ that is coarser than the cycle partition of
$\sigma$. Ardila, Rinc\'on and Williams~\cite[Corollary~7.9]{ARW} show that
the connected components of the positroid of $\sigma$ are the blocks of
$\Comp(\sigma)$, for either decoration of each fixed point (Lemma~\ref{lem:N}).
We write $L_n$ for the size of the largest block of $\Comp(\sigma)$, the
ground set of the largest connected component.

A block of $\Comp(\sigma)$ can be much larger than any cycle, since crossing
cycles are merged. So while the largest cycle of the Luce permutation is a
vanishing fraction of $n$ once $\beta\gg\sqrt n$~\cite{Cycles}, the positroid
can retain a component covering almost all labels much longer. It splits when $\sigma$ preserves a proper
cyclic interval of $[n]$ (Lemma~\ref{lem:split}). For the fast labels first the
basic such event is a \emph{clean cut} at $j$, meaning $\sigma([1,j])=[1,j]$:
the $j$ fastest labels all finish before the others.

\subsection{The clean-cut probability}
Write $d=\beta/n$ and $q=e^{-d}$, and let $(E_i)_{i\in\Z}$ be independent
mean-one exponentials. Put $X_i=e^{di}E_i$, an exponential clock of rate
$q^i$. The probability that all clocks with index at most $0$ finish before
all clocks with index above $0$ is
\begin{equation}\label{eq:p}
p(d)=\int_0^\infty\lambda e^{-\lambda t}
       \prod_{k\ge0}\bigl(1-e^{-t e^{dk}}\bigr)\dd t,
\qquad \lambda=\sum_{i\ge1}q^i=\frac1{e^d-1}.
\end{equation}
Proposition~\ref{prop:p} shows that $p(d)$ is the limit of the probability of
a clean cut at $j$ for $j$ and $n-j$ large, that $e^{-C/d}\le p(d)\le e^{-c/d}$
for absolute constants, and that
\begin{equation}\label{eq:kappa}
\kappa:=\lim_{d\downarrow0}-d\log p(d)
 =\log 2+\int_{\log 2}^\infty -\log(1-e^{-v})\,\frac{\dd v}{v}
 \approx 1.1524 .
\end{equation}
Proposition~\ref{prop:sharp-cut} sharpens this to
$p(d)\sim\sqrt{\pi\log2/d}\,e^{-\kappa/d}$.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $0<d_n\le 1$ and $\beta_n=nd_n$, and let $L_n$ be the size of the
largest connected component of the positroid of the Luce permutation at
$\beta_n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Fast labels first. If $np(d_n)\to0$ then $L_n/n\to1$ in probability.
If $np(d_n)\to\infty$ then $L_n/n\to0$ in probability.
\item Fast labels last. If $np(d_n)^2\to0$ then $L_n/n\to1$ in probability.
If $np(d_n)^2\to\infty$ then $L_n/n\to0$ in probability.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:scale}
Let $\beta_n\sim vn/\log n$ with $v>0$ fixed. With the fast labels first,
$L_n/n\to1$ in probability if $v<\kappa$ and $L_n/n\to0$ in probability if
$v>\kappa$. With the fast labels last the same holds with $2\kappa$ in place
of $\kappa$.
\end{corollary}

\begin{proof}
Here $d_n\sim v/\log n$, so by~\eqref{eq:kappa},
$\log\bigl(np(d_n)^s\bigr)=(1-s\kappa/v+o(1))\log n$, with $s=1$ for the fast
labels first and $s=2$ for the fast labels last. Apply
Theorem~\ref{thm:main}.
\end{proof}

Inside the window $np(d)^s=\Theta(1)$ the number of bulk splitting events is
of order one. Theorem~\ref{thm:window} shows that when $np(d_n)^s\to\rho$ these
events form a Poisson process, of intensity $\rho$ with the fast labels first
and $\rho/2$ with the fast labels last. The ranked component proportions converge to the ranked spacings of
its points. The largest limiting proportion has an atom at $1$ of mass
$e^{-\rho}$ or $e^{-\rho/2}$, respectively.

\subsection{Why two thresholds}
For the fast labels first, one clean cut at $j$ makes $[1,j]$ invariant, so
the expected number of splitting sites is about $np(d)$. When the fast
labels come last, the permutation is $\sigma\circ r$ with $r(i)=n+1-i$, and a
prefix $[1,j]$ need not be invariant. Paired clean cuts at $a$ and $n-a$
make the wrap-around interval $[1,a]\cup[n+1-a,n]$ invariant. Short invariant
intervals, including fixed points, can occur without such a pair. The two
cut events are asymptotically independent when their testing windows are
far apart in the regime used below, giving the comparison with $np(d)^2$.
Lemma~\ref{lem:large} shows that, under bounded displacement, every invariant
bipartition with both sides larger than $4R$ requires a reflected pair;
Lemma~\ref{lem:short} controls the remaining short intervals below threshold.

\subsection{The measurement map}
Galashin's critical measurement map~\cite{Galashin} has a gauge symmetry. It
is unchanged when the angles in any one component of a crossing graph of
chords, one chord for each label, are shifted together, and these components
refine the positroid components. A companion paper~\cite{Loopless} argues
that these shifts are all of the gauge directions. In
Section~\ref{sec:measure} we show that, at $\beta=dn$ with $d$ fixed, the number
of components divided by $n$ converges in probability to a profile that tends
to $0$ as $d\downarrow0$ and to $1$ as $d\to\infty$. With the fast labels first, the limit is the expected reciprocal
size of a component in a two-sided limit graph. With the fast labels last, it
is exactly $p(d)^2$ (Theorem~\ref{thm:gauge}). The density tends to $0$
whenever $\beta=o(n)$ (Theorem~\ref{thm:sublinear}). In the window with the fast
labels last, the crossing-graph blocks are the spacings of the union of two
independent Poisson processes, and the positroid blocks are the spacings of one
of them
(Theorem~\ref{thm:joint}).

\subsection{Relation to earlier work}
The model with geometric rates is the geometric case of the regenerative
permutations of Pitman and Tang~\cite{PT}: they give the one-sided splitting
probability, the regeneration at clean cuts and the direct-sum decomposition
of the infinite permutation into blocks. Cristali et al.~\cite{Cristali}
study the first block of that decomposition as the bias tends to zero, with
their parameter $p$ equal to $1-e^{-d}$ here; they show that its size $K$
satisfies $(1-e^{-d})\log K\to\kappa$ in probability, and their Lemma~5 is a
lower bound by $e^{-\kappa/(1-e^{-d})}$ on the cut integral~\eqref{eq:p}
without its $k=0$ factor. So the exponential scale and the constant $\kappa$
are theirs. What is new here is the component observable and the two
finite-$n$ thresholds, with the comparison between the finite cut
probabilities and $p(d)$, the reflected pairing for the fast labels last,
and the bound on mass in short invariant intervals. On the deterministic
side, permutations with no proper invariant interval were counted by
Callan~\cite{Callan}, and Blitvi\'c~\cite{Blitvic} decomposed permutations
through the finest noncrossing coarsening of their cycle partitions.
A companion note~\cite{IntervalCuts} measures how close the positroid comes
to splitting along a cyclic interval $I$, by the number of labels of $I$
that the permutation sends out of $I$; an invariant interval is the case in
which this number is zero.

\subsection{Numerics}
Table~\ref{tab:num} shows the simulated $L_n/n$ at $\beta=cn/\log n$. The
curves line up across $n$ on this scale, and the transitions sit near $c=1$
and $c=2$. The level $np(d)^s=\rho$ occurs at $\beta=nd$, with $d$ given by
Corollary~\ref{cor:cut-level}. The $\tfrac{s}{2}\log\log n$ term in the
denominator puts this level below $s\kappa n/\log n$ for all sufficiently
large $n$. For $s=1$ and $\rho=1$, solving the equation numerically gives
$\beta\approx(0.98,1.00,1.01)\,n/\log n$ at $n=5000,20000,80000$.

Short invariant intervals hide the window at these sizes when the fast labels
come first. Lemma~\ref{lem:short} shows that they hold $o(n)$ labels, but
their share falls slowly: at the level $np(d)=1$, blocks of at most $200$
labels hold $4.4\%$, $3.6\%$ and $3.1\%$ of the labels at $n=5000$, $20000$
and $80000$, spread through the bulk. So the atom of
Theorem~\ref{thm:window} at $L_n/n=1$, of mass $e^{-1}\approx0.37$, is not
seen directly: in $200$ samples at each $n$, with standard errors near
$0.035$, $L_n/n>0.97$ occurred with
frequency $0$, $0$ and $0.015$. Measured against the labels outside those
blocks, the frequency was $0.405$, $0.440$ and $0.360$. With the fast labels
last, an invariant interval must lie close to its reflection, so short
blocks are rare, and at the level $np(d)^2=1$ the frequency of $L_n/n>0.97$
was $0.585$, $0.665$ and $0.640$, against $e^{-1/2}\approx0.61$. The numerics
enter no proof.

\begin{table}[tbp]
\centering
\begin{tabular}{lrrrrrr}
\toprule
& $n$ & $c=0.5$ & $1$ & $1.5$ & $2$ & $3$\\
\midrule
fast labels first & 5\,000 & 0.98 & 0.74 & 0.16 & 0.05 & 0.01\\
 & 20\,000 & 0.98 & 0.86 & 0.12 & 0.03 & 0.01\\
 & 80\,000 & 0.99 & 0.79 & 0.09 & 0.02 & 0.00\\
\midrule
fast labels last & 5\,000 & 1.00 & 1.00 & 0.97 & 0.76 & 0.16\\
 & 20\,000 & 1.00 & 1.00 & 1.00 & 0.78 & 0.10\\
 & 80\,000 & 1.00 & 1.00 & 1.00 & 0.79 & 0.08\\
\bottomrule
\end{tabular}
\caption{Mean of $L_n/n$ over fifty samples at $\beta=cn/\log n$; the
standard errors are at most $0.04$, and largest near the transitions. The clocks
were sampled in log space, and $\Comp(\sigma)$ was computed by a single stack
sweep around the circle.}
\label{tab:num}
\end{table}

\section{Components and invariant intervals}\label{sec:comp}

A \emph{cyclic interval} is a nonempty proper subset of $[n]$ consisting of
consecutive points of the circle. A set $I$ is \emph{invariant} for $\sigma$
if $\sigma(I)=I$.

\begin{lemma}[{\cite[Corollary~7.9]{ARW}}]\label{lem:N}
The connected components of the positroid of a decorated permutation
$\sigma$ are the blocks of $\Comp(\sigma)$, for either decoration of each
fixed point.
\end{lemma}

\begin{proof}
Corollary~7.9 of~\cite{ARW} characterizes the component partition as the
finest noncrossing partition in which $i$ and $\sigma(i)$ lie in the same
block for every $i$. Iterating this condition around each cycle gives exactly
coarseness with respect to the cycle partition. At a fixed point the
condition is empty, for either decoration.
\end{proof}

\begin{lemma}\label{lem:split}
If $I$ is an invariant cyclic interval, every block of $\Comp(\sigma)$ lies in
$I$ or in its complement. Any two points in different blocks are separated in
this way by some invariant cyclic interval. Consequently, if every invariant
cyclic interval has a side (the interval or its complement) of size at most
$s$, and $U_s$ is the union of all invariant cyclic intervals of size at most
$s$, then $L_n\ge n-|U_s|$.
\end{lemma}

\begin{proof}
The bipartition into $I$ and its complement is noncrossing and coarser than
the cycle partition, which gives the first claim. For the second, take the
block $B$ of one point and the open cyclic gap between successive elements of
$B$ that contains the other point; if $B$ is a singleton, take its complement
as the gap. Every block other than $B$ lies in a single gap of $B$, since a
block meeting two gaps would have points alternating with two points of $B$
around the circle. So the chosen gap is a union of whole blocks, each a union
of cycles, and it is invariant. Under the size assumption, a point on the
smaller side of any such separation lies in $U_s$, so any two points outside
$U_s$ lie in the same block.
\end{proof}

\section{The clean-cut probability}\label{sec:cut}

Throughout, $0<d\le1$, $q=e^{-d}$, and $X_i=e^{di}E_i$ as in the
introduction. For the fast labels first, the clock of label $i\in[n]$ can be
taken to be $X_i$ up to a common constant, so $\sigma(i)$ is the rank of $X_i$
among $X_1,\dots,X_n$. For the fast labels last the clock of label $i$ can be
taken to be $e^{-d(n+1)}X_{r(i)}$, so that permutation is $\sigma\circ r$. A
\emph{clean cut} at $j\in\{1,\dots,n-1\}$ is the event $\sigma([1,j])=[1,j]$,
that every clock with index at most $j$ precedes every clock with index above
$j$. Write $p_{n,j}(d)$ for its probability.

On the two-sided clock space put
$C_j=\{\max_{i\le j}X_i<\min_{i>j}X_i\}$ for $j\in\Z$. Shifting the indices
rescales all the clocks by a common factor, so the indicators $\one_{C_j}$
form a stationary sequence. Both extremes exist almost surely: for each $t>0$,
$\sum_{k\ge0}\Pr(X_{j-k}>t)<\infty$, and the number of right clocks below $t$
is almost surely finite since their rates are summable. For an integer
$R\ge1$ let $C_j^{[R]}$ be the event that the $R$ clocks on each side of $j$,
with indices $j-R+1,\dots,j+R$, are separated in the same way, and put
$p_R(d)=\Pr(C_j^{[R]})$.

\begin{proposition}\label{prop:p}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Pr(C_0)=p(d)$, given by~\eqref{eq:p}.
\item For all integers $R\ge1$ and all $j$ with $\min(j,n-j)\ge R$,
\begin{equation}\label{eq:trunc}
0\le p_{n,j}(d)-p(d)\le p_R(d)-p(d)\le D_R(d):=\sum_{h>R}hq^h
\le B\,(R/d+d^{-2})\,e^{-dR},
\end{equation}
with $B$ absolute.
\item There are absolute constants $0<c\le C$ with
\begin{equation}\label{eq:pbounds}
e^{-C/d}\le p(d)\le e^{-c/d}\qquad(0<d\le1).
\end{equation}
\item For each $a>0$ and $A>0$ there are $K$ and $n_0$ such that for
$n\ge n_0$, $a/\log n\le d\le 1$ and $R=\lceil K(\log n)^2\rceil$, one has
$D_R(d)\le p(d)n^{-A}$, and hence
\begin{equation}\label{eq:ratio}
1\le p_{n,j}(d)/p(d)\le p_R(d)/p(d)\le 1+n^{-A}
\qquad\text{whenever }\min(j,n-j)\ge R .
\end{equation}
\item The limit~\eqref{eq:kappa} holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) At $j=0$ the minimum of the right clocks is exponential with rate
$\lambda=\sum_{i\ge1}q^i$ and independent of the left clocks. Condition on it
and use $\Pr(X_{-k}<t)=1-e^{-te^{dk}}$.

(ii) In the common coupling, the finite cut event tests a subset of the pairs
tested by $C_j$ and a superset of those tested by $C_j^{[R]}$, which gives the
first two inequalities. If the truncated cut holds but $C_j$ fails, some pair
$i\le j<k$ has $k-i>R$ and $X_k<X_i$, an event of probability
$q^{k-i}/(1+q^{k-i})\le q^{k-i}$. There are $h$ crossing pairs at distance
$h$. The final bound follows by summing the series and using
$1-q\ge(1-e^{-1})d$.

(iii) Let $g(t)=-\log(1-e^{-t})$ and
\[
J(t)=\int_0^\infty g(te^x)\dd x=\int_t^\infty g(v)\frac{\dd v}{v}\qquad(t>0),
\]
which is finite since $g(v)=O(e^{-v})$ at infinity. Since $g$ is decreasing,
\begin{equation}\label{eq:riemann}
J(t)\le d\sum_{k\ge0}g(te^{dk})\le J(t)+d\,g(t).
\end{equation}
For the lower bound, ask that every left clock be below $1$ and every right
clock above $1$. This has probability $\exp[-\lambda-\sum_{k\ge0}g(e^{dk})]$,
and~\eqref{eq:riemann} with $d\lambda\le1$ gives $p(d)\ge e^{-C/d}$ with
$C=1+J(1)+g(1)$. For the upper bound, split~\eqref{eq:p} at $t=1$. Below $1$
there are at least $1/d$ factors with $e^{dk}\le e$, each at most
$1-e^{-e}$. Above $1$ the integral is at most $e^{-\lambda}$, and
$d\lambda\ge1/(e-1)$. So $p(d)\le 2e^{-c_0/d}$ for an absolute $c_0>0$, which
gives $p(d)\le e^{-c_0/(2d)}$ for small $d$. On the remaining compact range of
$d$, the necessary event $X_0<X_1$ gives $p(d)\le1/(1+e^{-1})<1$. Decreasing
the constant gives~\eqref{eq:pbounds}.

(iv) Divide~\eqref{eq:trunc} by the lower bound in~\eqref{eq:pbounds}. The
prefactor $R/d+d^{-2}$ is $O_{a,K}((\log n)^3)$, $e^{-dR}\le n^{-aK}$ and
$1/p(d)\le n^{C/a}$, so any $K>(A+C/a+1)/a$ works for large $n$.

(v) Let $F(t)=t+J(t)$. The integrand in~\eqref{eq:p} is
$\lambda\exp[-F_d(t)/d]$ with $F_d(t)=d\lambda t+d\sum_{k\ge0}g(te^{dk})$. By
\eqref{eq:riemann} and $d\lambda\to1$, $F_d\to F$ uniformly on compact subsets
of $(0,\infty)$. Since $J(t)\to\infty$ as $t\downarrow0$ and $F(t)\ge t$, the
function $F$ attains its minimum in $(0,\infty)$. Take $0<a<b$ with the
minimizer inside, $J(a)>\min F+1$ and $b>\min F+1$. The part of~\eqref{eq:p}
below $a$ is at most $\lambda a\,e^{-J(a)/d}$, and the part above $b$ is at
most $e^{-\lambda b}$. On $[a,b]$ uniform convergence gives an upper bound
$\lambda(b-a)\exp[-(\min F-o(1))/d]$, and for every $\eta>0$ a fixed
neighbourhood of the minimizer gives a lower bound of the form
$\exp[-(\min F+\eta)/d]$ for small $d$. Since $d\log\lambda\to0$, this gives
$-d\log p(d)\to\min F$. Finally $F'(t)=1-g(t)/t$ changes sign once, at the
solution of $g(t)=t$, which is $t=\log2$; this gives~\eqref{eq:kappa}.
\end{proof}

\begin{remark}
The expression in~\eqref{eq:kappa} is the constant $b\approx1.1524$ of
Cristali et al.~\cite{Cristali}, after the substitution $v=(\log 2)e^x$. Their
Lemma~5 bounds from below the same integral without its $k=0$ factor, by
$e^{-\kappa/(1-e^{-d})}$, so the lower half of part~(v) is essentially in
their paper. The proof above uses~\eqref{eq:p} directly.
\end{remark}

\begin{proposition}\label{prop:sharp-cut}
As $d\downarrow0$, the clean-cut probability in~\eqref{eq:p} satisfies
\[
p(d)=\sqrt{\frac{\pi\log 2}{d}}\,e^{-\kappa/d}(1+o(1)).
\]
More precisely,
\[
p(d)=\sqrt{\frac{\pi\log 2}{d}}\,e^{-\kappa/d}\bigl(1+c_1d+O(d^2)\bigr),
\qquad c_1=\frac{11}{48}+\frac{1}{24\log 2}\approx0.2893.
\]
\end{proposition}

\begin{proof}
Write $S_d(t)=\sum_{k\ge0}g(te^{kd})$ and $h_t(x)=g(te^x)$.
The composite trapezoidal rule gives
\[
S_d(t)=J(t)/d+g(t)/2+O(d).
\]
Indeed, on $[u,u+d]$ the trapezoidal error is the integral of $h_t''(x)$
against $(x-u)(u+d-x)/2$, by two integrations by parts.
Here $h_t'(x)=-te^x/(e^{te^x}-1)$ increases to zero, so the sum of the
errors divided by $d$ is bounded by
$(d/8)\int_0^\infty h_t''(x)\,\dd x=(d/8)t/(e^t-1)\le d/8$.
Using $\lambda=d^{-1}-1/2+O(d)$, we obtain, uniformly on compact intervals
in $(0,\infty)$,
\[
e^{-\lambda t-S_d(t)}
=e^{-F(t)/d}\exp\bigl((t-g(t))/2\bigr)(1+O(d)),
\qquad F(t)=t+J(t).
\]
The minimum of $F$ is at $m=\log 2$, where $g(m)=m$, $g'(m)=-1$,
$F(m)=\kappa$ and $F''(m)=2/m$.

Since $g(v)\ge-\log v$ for $0<v\le1$, we can choose $0<a<m<b$
with $J(a)>\kappa+1$ and $b>\kappa+1$. By~\eqref{eq:riemann} the
contribution to~\eqref{eq:p} from $t<a$ is at most
$\lambda a e^{-J(a)/d}$. That from $t>b$ is at most $e^{-\lambda b}$.
Both are $o(d^{-1/2}e^{-\kappa/d})$. On $[a,b]$, outside a fixed small
neighbourhood of $m$, $F$ exceeds $\kappa$ by a positive constant.
Inside the neighbourhood set $t=m+\sqrt d\,x$. After taking out
$\sqrt d\,e^{-\kappa/d}$, the integrand without $\lambda$ tends to
$e^{-x^2/m}$ and is bounded by $C e^{-c x^2}$ for some $C,c>0$ by
Taylor's formula. Dominated convergence gives the factor $\sqrt{\pi m}$.
Multiplying by $\lambda\sim d^{-1}$ gives the result.

\emph{The next term.} The trapezoidal kernel $(x-u)(u+d-x)/2$ has mean
$d^2/12$ on $[u,u+d]$. Replacing it by its mean costs at most
$d^3\int_u^{u+d}|h_t'''|$ per cell, and $\int_0^\infty|h_t'''|$ is bounded
uniformly for $t\in[a,b]$. Hence
$S_d(t)=J(t)/d+g(t)/2-d\,h_t'(0)/12+O(d^2)$ uniformly there. With
$\lambda=d^{-1}-1/2+d/12+O(d^2)$ this gives
\[
e^{-\lambda t-S_d(t)}=e^{-F(t)/d}A(t)\bigl(1+dH(t)+O(d^2)\bigr),
\]
where $A(t)=e^{(t-g(t))/2}$ and $H(t)=-\bigl(t+t/(e^t-1)\bigr)/12$.
Near $m$, change variable to $y$ with $F(t)=\kappa+f_2y^2/2$, where
$f_j=F^{(j)}(m)$. The inverse is $t=m+y+u_2y^2+u_3y^3+O(y^4)$ with
$u_2=-f_3/(6f_2)$ and $u_3=5f_3^2/(72f_2^2)-f_4/(24f_2)$. The odd terms
integrate to zero, the fourth moment enters only at order $d^2$, and the
Gaussian moment $d/f_2$ gives the relative correction $d\bigl(B_2/f_2+H(m)\bigr)+O(d^2)$ to the integral,
where $B_2=3u_3+3u_2A'(m)+A''(m)/2$. With $d\lambda=1-d/2+O(d^2)$, the
coefficient in $p(d)$ is $B_2/f_2+H(m)-1/2$. From $g(m)=m$, $g'(m)=-1$,
$g''(m)=2$ and $g'''(m)=-6$ we get $f_2=2/m$, $f_3=-2/m-4/m^2$,
$f_4=6/m+6/m^2+12/m^3$, $A'(m)=1$, $A''(m)=0$ and $H(m)=-m/6$. The
coefficient simplifies to $c_1$.
\end{proof}

\begin{corollary}\label{cor:cut-level}
Fix $s\in\{1,2\}$ and $\rho>0$. If $0<d_n\le1$ and $np(d_n)^s=\rho$, then
\[
\frac{s\kappa}{d_n}
=\log n+\frac{s}{2}\log\log n
 +\frac{s}{2}\log\!\left(\frac{\pi\log 2}{s\kappa}\right)
 -\log\rho+o(1).
\]
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:p}(iii), $p$ is bounded below away from zero
on every $[\delta,1]$ with $0<\delta\le1$, so $d_n\to0$.
Then~\eqref{eq:kappa} gives $d_n(\log n-\log\rho)\to s\kappa$.
Take logarithms in Proposition~\ref{prop:sharp-cut} and insert
$\log(1/d_n)=\log\log n-\log(s\kappa)+o(1)$.
\end{proof}

\begin{remark}
The $o(1)$ error in Corollary~\ref{cor:cut-level} is still about one per
cent of $\beta$ with the fast labels first, and two to four per cent with
the fast labels last, at $n=5000$--$80000$. Keeping the term $c_1d$ of
Proposition~\ref{prop:sharp-cut} and solving
$\log n-\log\rho+\frac s2\log(\pi\log2/d)-s\kappa/d+sc_1d=0$ for $d$ instead
locates the level $np(d)^s=1$ within $0.01$ per cent of the value from
numerical quadrature of~\eqref{eq:p} with the fast labels first, and
within $0.06$ per cent with the fast labels last, at the same $n$.
\end{remark}

\section{Fragmentation above the thresholds}\label{sec:above}

\begin{lemma}\label{lem:second}
Let $u_h(d)$ be the probability of a clean cut at $h\ge1$ for the clocks with
indices $1,2,\dots$ only. Then
\begin{equation}\label{eq:pair}
\Pr(C_j\cap C_{j+h})=p(d)\,u_h(d),\qquad
\sup_{0<d\le1}\sum_{h\ge1}\bigl(u_h(d)-p(d)\bigr)<\infty .
\end{equation}
\end{lemma}

\begin{proof}
By stationarity take $j=0$ and condition on the left clocks and on $C_0$. Given
these, the right clocks are independent exponentials conditioned to exceed
the left maximum $M$; the conditioning event has probability $e^{-\lambda M}>0$,
and by memorylessness, after subtracting $M$ they are independent with their
original rates. On $C_0$ the cut at $h$ is the separation of the clocks
$1,\dots,h$ from the later right clocks, which has probability $u_h$. This
regeneration is Pitman and Tang's~\cite[Proposition~1.7]{PT}.

After rescaling, $u_h$ is given by~\eqref{eq:p} with only the factors
$0\le k<h$, so $u_h$ decreases to $p$. Adding back the left clocks can spoil
the cut only through an inversion between an index at most $0$ and one above
$h$, so as in~\eqref{eq:trunc},
\begin{equation}\label{eq:uh}
0\le u_h(d)-p(d)\le \frac{q^{h+1}}{(1-q)^2}.
\end{equation}
For $m=\lfloor d^{-1/2}\rfloor$ and $1\le h\le m$, the bound $1-e^{-y}\le y$
in the integral gives
\[
u_h\le e^{dh(h-1)/2}\,h!\,\lambda^{-h}\le e^{1/2}\bigl(B_1\sqrt d\bigr)^h
\]
with $B_1$ absolute, using $h!\le h^h$, $h\le d^{-1/2}$ and
$\lambda^{-1}\le(e-1)d$. For small $d$ the sum up to $m$ is bounded by a
geometric series of ratio at most $1/2$. From $m+1$ to $H=\lceil d^{-3}\rceil$,
monotonicity bounds the sum by $He^{1/2}(B_1\sqrt d)^m\to0$. Above $H$,
\eqref{eq:uh} gives $O(d^{-3}e^{-dH})$. On the remaining range, with $d$ bounded
below, the sum of~\eqref{eq:uh} is bounded uniformly.
\end{proof}

For a finite set $J_*\subset\Z$ of size $M_*$, the count
$N_1=\sum_{j\in J_*}\one_{C_j}$ has mean $M_*p$ and, by~\eqref{eq:pair},
variance at most $B_2M_*p$ with $B_2$ absolute: at each lag $h$ there are at
most $M_*$ pairs, each with covariance $p(u_h-p)$. Let $C^L,C^R$ be two
independent copies of the cut process and, for an integer $b$, let
$N_2=\sum_{j\in J_*}\one_{C^L_j}\one_{C^R_{b-j}}$. It has mean $M_*p^2$, and its
covariance at lag $h$ is $p^2(u_h^2-p^2)\le2p^2(u_h-p)$, so its variance is at
most $B_3M_*p^2$. Chebyshev's inequality gives
\begin{equation}\label{eq:cheb}
\Pr(N_1=0)\le\frac{B_2}{M_*p},\qquad \Pr(N_2=0)\le\frac{B_3}{M_*p^2}.
\end{equation}

\begin{lemma}\label{lem:local}
Let $G_R$ be the event that there is no inversion $X_k<X_i$ with
$1\le i<k\le n$ and $k-i>R$. Then
\begin{equation}\label{eq:GR}
\Pr(G_R^c)\le n\sum_{h>R}q^h\le B_4(n/d)e^{-dR}.
\end{equation}
On $G_R$, $|\sigma(i)-i|\le R$ for every $i$, and every truncated cut
$C_j^{[R]}$ whose window lies in $[n]$ is a clean cut of $\sigma$. For each
$a>0$ and $K>2/a$, with $R=\lceil K(\log n)^2\rceil$, $\Pr(G_R^c)\to0$
uniformly in $a/\log n\le d\le1$.
\end{lemma}

\begin{proof}
The bound~\eqref{eq:GR} is the two-exponential calculation of
Proposition~\ref{prop:p}(ii). If $\sigma(i)>i+R$, at least $R+1$ later labels
finish before $i$, and one of them is at distance more than $R$; the case
$\sigma(i)<i-R$ is symmetric. A crossing inversion missed by the window of
$C_j^{[R]}$ would have distance more than $R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, fragmentation, fast labels first]
Assume $np(d_n)\to\infty$. In the common coupling, every two-sided cut $C_j$
with $1\le j\le n-1$ is a clean cut of $\sigma$, since the finite event tests
fewer pairs. Fix $m\ge2$ and divide $[0,n]$ into $m$ equal intervals. The
open middle half of each contains $\Theta_m(n)$ cut sites, and~\eqref{eq:cheb}
with a union bound over the $m$ intervals gives a clean cut in each with
probability tending to one. Each clean cut is an invariant prefix, so by
Lemma~\ref{lem:split} no block of $\Comp(\sigma)$ straddles it, and
$L_n\le2n/m$. Since $m$ is arbitrary, $L_n/n\to0$ in probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, fragmentation, fast labels last]
Assume $np(d_n)^2\to\infty$. By~\eqref{eq:pbounds}, eventually
$d_n>2c/\log n$. Fix $a\in(0,2c)$ and take $R=\lceil K(\log n)^2\rceil$ as in
Lemma~\ref{lem:local}. Sample two independent two-sided clock environments,
and build the finite clocks from the left copy on $i\le\lfloor n/2\rfloor$
and from the right copy on $i>\lfloor n/2\rfloor$; these have the required
independent laws. Divide $[0,n/2]$ into $m$ equal intervals, and consider the
cut sites $j$ in the open middle half of each. For large $n$, the windows of
radius $R$ around $j$ and around $n-j$ lie in the respective halves.
By~\eqref{eq:cheb} with $b=n$, with probability tending to one each of these
sets contains a $j$ with $C^L_j$ and $C^R_{n-j}$ both holding. These imply the
truncated cuts in the finite environment, and on $G_R$ they are clean cuts of
$\sigma$ at $j$ and at $n-j$. Then $\sigma$ preserves $[1,j]$ and $[1,n-j]$,
hence also $[1,j]\cup[n-j+1,n]$, and since $r$ preserves this set too, it is
invariant for $\sigma\circ r$. For the selected $0=j_0<j_1<\dots<j_m<n/2$,
Lemma~\ref{lem:split} confines each block to one of the differences of these
nested intervals, of sizes $2(j_i-j_{i-1})$, or to the central complement, of
size $n-2j_m$. Each is at most $2n/m$. Since $\Pr(G_R)\to1$ and $m$ is
arbitrary, $L_n/n\to0$ in probability.
\end{proof}

The positroid also fragments when $d_n>1$. A clean cut at $j$ is the event
that $E_i/E_k<e^{d(k-i)}$ for all $i\le j<k$, which can only grow with $d$
when the clocks $E_i$ are fixed. The two proofs above apply at $d_n=1$, where
$np(1)^s\to\infty$, and the clean cuts they find persist at every larger $d$,
so the same bound $L_n\le2n/m$ holds.

\section{The giant component below the thresholds}\label{sec:below}

Below the thresholds we must rule out all invariant cyclic intervals with
both sides large, and show that the short ones carry little mass. The first
step is a local bound that uses only the near-equality of nearby rates.

\begin{lemma}\label{lem:interval}
Let $w=\lfloor\min(n/8,1/(8d))\rfloor$. There are absolute constants
$A_0,\gamma>0$ such that for every cyclic interval $S$ of length
$1\le m\le n/2$,
\begin{equation}\label{eq:interval}
\Pr\bigl(\sigma(S)\text{ is a cyclic interval}\bigr)\le
A_0\exp[-\gamma\min(m,w)].
\end{equation}
Moreover, for each fixed $m\ge2$, $\Pr(\sigma(S)\text{ is a cyclic interval})\to0$
uniformly over linear intervals $S$ of length $m$, and
$\sup_{i,k\in[n]}\Pr(\sigma(i)=k)\to0$, as $n\to\infty$ and $d\to0$.
\end{lemma}

\begin{proof}
Some boundary between $S$ and its complement has $b=\min(\lfloor m/2\rfloor,w)$
consecutive labels on each side in linear order: for a non-wrapping $S$ use
the longer exterior side, of length at least $(n-m)/2$, and for a wrapping $S$
use the longer of its two linear pieces next to the linear complement. Among
these $2b$ labels the rates differ by a factor at most $e$. Form
$\lfloor b/2\rfloor$ disjoint groups of four, each with two inside and two
outside clocks. In each group, the probability of the time order
inside--outside--inside--outside is at least $\rho=(4e)^{-4}$, since each next
minimum among at most four comparable clocks has probability at least
$1/(4e)$ and the residual clocks keep their rates. The groups are independent,
and any such alternation contradicts the cyclic contiguity of $\sigma(S)$.
Since $\lfloor b/2\rfloor\ge\min(m,w)/4-2$, this gives~\eqref{eq:interval}.

For fixed $m\ge2$ and linear $S$, choose two inside labels and the $w$ exterior
labels nearest to $S$ on its longer side. After a common rescaling their rates
lie in $[e^{-1},e]$. Fix $0<u<U$ and $\delta>0$. The probability that an inside
clock falls outside $[u,U]$, or that the two inside times are within $\delta$
of each other, is at most $2eu+2e^{-U/e}+2e\delta$. Otherwise, an exterior
clock before the earlier inside clock and one between the two inside clocks
give an alternation in the cyclic rank order. Given the inside times, each
exterior clock lies in $(0,u)$, and in the gap between the inside times, with
probability bounded below uniformly, by the density bound $e^{-1}e^{-eU}$ on
$[0,U]$. By independence both happen for some exterior clock with probability
tending to one as $w\to\infty$. Letting $u,\delta\downarrow0$ and $U\uparrow\infty$
gives the claim.

For the singleton bound, choose $w$ labels next to $i$ on its longer side and
condition on $E_i=t\in[u,U]$. The number of these clocks finishing before
$i$ is a sum of independent Bernoulli variables with success probabilities in
$[\eta,1-\eta]$, $\eta=\eta(u,U)>0$. A Bernoulli variable with parameter $v$
has characteristic function of squared modulus
$1-4v(1-v)\sin^2(\theta/2)$, and the other labels contribute factors of
modulus at most one. Extracting the atom at $k$ by Fourier inversion on
$[-\pi,\pi]$ and using $\sin(|\theta|/2)\ge|\theta|/\pi$ bounds it by
$C_\eta w^{-1/2}$. The probability that $E_i\notin[u,U]$ is small uniformly in
$i$.
\end{proof}

\begin{lemma}\label{lem:short}
For either arrangement, suppose $1/d\ge b_0\log n$ eventually for some fixed
$b_0>0$. For fixed $K>0$ let $R=\lceil K(\log n)^2\rceil$. Then the union
$U_{4R}$ of all invariant cyclic intervals of length at most $4R$ satisfies
$\E|U_{4R}|=o(n)$.
\end{lemma}

\begin{proof}
For the fast labels first, an invariant $I$ has $\sigma(I)=I$, a cyclic
interval. For the fast labels last, $\sigma(r(I))=I$, and we apply
Lemma~\ref{lem:interval} to $S=r(I)$. Either way~\eqref{eq:interval} bounds the
probability that an interval of length $m$ is invariant by
$A_0e^{-\gamma\min(m,w)}$, and $w\ge(b_0/16)\log n$ eventually. Fix $M\ge2$. At
length $1$, invariance is the atom $\sigma(i)=i$ or $\sigma(r(i))=i$, whose
probability tends to zero uniformly. At each length $2\le m\le M$ the linear
intervals contribute $o(n)$ to the expected total size by the second part of
Lemma~\ref{lem:interval} (reflection preserves linearity), and the at most
$m-1$ wrapping intervals contribute at most $m(m-1)$. For larger lengths there
are $n$ cyclic intervals of each length, and summing their sizes and dividing
by $n$ gives at most
\[
A_0\sum_{m>M}me^{-\gamma m}+O\bigl(R^2e^{-\gamma w}\bigr).
\]
The error term tends to zero since $R=O((\log n)^2)$ and $w\ge(b_0/16)\log n$.
Let $M\to\infty$. Summing sizes bounds the union even with overlaps.
\end{proof}

\begin{lemma}\label{lem:large}
Let $\sigma$ be the permutation of clock ranks, so that the decorated
permutation is $\sigma$ with the fast labels first and $\sigma\circ r$ with
them last; invariance below is for the decorated permutation, while the
displacement bound and the clean cuts are for $\sigma$.
Suppose $\max_i|\sigma(i)-i|\le R$, and some invariant cyclic interval and its
complement both have more than $4R$ points. For the fast labels first, there
is a clean cut at some $j$ with $\min(j,n-j)\ge R$. For the fast labels last,
there are clean cuts at some $a$ and $n-a$, each at least $R$ from $0$ and
$n$, and more than $4R$ apart.
\end{lemma}

\begin{proof}
One side of the invariant bipartition is a linear interval $I=(a,b]$ with
$0\le a<b\le n$. Let $I'=I$ for the fast labels first and
$I'=r(I)=(n-b,n-a]$ for the fast labels last, so that $\sigma(I')=I$. Writing
$I'=(a',b']$, the displacement bound gives $|a'-a|\le R$ and $|b'-b|\le R$,
comparing minima and maxima under a bijection that moves no point by more than
$R$. An index $i\le a'$ does not map into $I$, and does not map above $b$
since $\sigma(i)\le a'+R\le a+2R<b$. An index $i>b'$ does not map into $I$,
nor to an index at most $a$, since $\sigma(i)\ge b'+1-R\ge b+1-2R>a$. So the
left exteriors map onto each other, and so do the right ones. Comparing sizes
gives $a'=a$ and $b'=b$, and each nontrivial endpoint is a clean cut.

For the fast labels first, if neither endpoint lay in $[R,n-R]$, either both
would lie near one end, giving $b-a\le R$, or near opposite ends, giving
$n-b+a\le2R$; both contradict the size assumptions. For the fast labels last,
$a'=a$ forces $a+b=n$. The complement has size $2a>4R$ and the interval has
size $b-a>4R$, which gives the distance claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, giant component]
Let $s=1$ for the fast labels first and $s=2$ for the fast labels last, and
suppose $np(d_n)^s\to0$. By~\eqref{eq:pbounds}, eventually
$1/d_n>\log n/(sC)$. Fix $a>0$ so small that $\gamma/(16a)>4$, with $\gamma$
from~\eqref{eq:interval}. Take $K$ large enough for~\eqref{eq:ratio} with
$A=3$ and for Lemma~\ref{lem:local}, and put $R=\lceil K(\log n)^2\rceil$.

First let $d_n\le a/\log n$. Consider an invariant bipartition with both sides
larger than $4R$, and its smaller side, of size $m\le n/2$. For large $n$, both
$m$ and $w$ are at least $\log n/(16a)$, so~\eqref{eq:interval}, applied to the
smaller side or to its reflection, bounds the probability by
$A_0n^{-\gamma/(16a)}$. There are at most $n^2$ cyclic intervals, so with
probability tending to one there is no such bipartition.

Now let $d_n>a/\log n$, and work on $G_R$, whose probability tends to one by
Lemma~\ref{lem:local}. For the fast labels first, Lemma~\ref{lem:large} would
give a clean cut at a site at least $R$ from the ends. There are at most $n$
such sites, so by~\eqref{eq:ratio} the probability is at most
$np_R(d)\le np(d)(1+n^{-3})\to0$. For the fast labels last,
Lemma~\ref{lem:large} would give a reflected pair of clean cuts more than $4R$
apart. Each implies its truncated cut, and the two truncated events depend on
disjoint sets of clocks, so the pair has probability at most $p_R(d)^2$. There
are at most $n$ reflected pairs, giving the bound
$np(d)^2(1+n^{-3})^2\to0$.

The first bound is uniform in $d_n\le a/\log n$, and the second holds along
the terms with $d_n>a/\log n$, since $np(d_n)^s\to0$ and Lemma~\ref{lem:local}
is uniform in $a/\log n\le d\le1$. So the two cases combine for a sequence
that moves between the ranges.
So in both ranges, with probability tending to one, every invariant cyclic
interval has a side of size at most $4R$. By Lemma~\ref{lem:short} and Markov's
inequality, $|U_{4R}|/n\to0$ in probability, and Lemma~\ref{lem:split} gives
$L_n\ge n-|U_{4R}|$. Hence $L_n/n\to1$ in probability. The bound on $U_{4R}$ is
needed even when there are no clean cuts, since short invariant intervals
occur at every temperature.
\end{proof}

\section{Inside the window}\label{sec:window}

Theorem~\ref{thm:main} leaves open the window $np(d)^s=\Theta(1)$. This
section identifies the limit there. The splitting events form a Poisson
process, and the components are the spacings of its points.

\begin{theorem}\label{thm:window}
Fix $s\in\{1,2\}$ and $\rho\in(0,\infty)$, and let $0<d_n\le1$ with
$np(d_n)^s\to\rho$. Let $R=\lceil K(\log n)^2\rceil$ with $K$ large. With the
fast labels first ($s=1$), consider the clean cuts at $R\le j\le n-R$ and the
points $j/n$. With the fast labels last ($s=2$), consider the depths
$R\le a<n/2$ with clean cuts at both $a$ and $n-a$ of the fast-first
permutation $\sigma_1$ (the ranks of the clocks), and the points
$2a/n$. For even $n$ the depth $a=n/2$ is excluded: there the two cuts
coincide, and the point $2a/n=1$ would be the fixed endpoint of $[0,1]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item These points converge in distribution to a Poisson process on $[0,1]$
of intensity $\lambda_s$, where $\lambda_1=\rho$ and $\lambda_2=\rho/2$. For
every $\varepsilon_n\to0$, two of them lie within $\varepsilon_n$ of each
other with probability tending to zero.
\item Let $V_n$ be the block sizes of $\Comp(\sigma)$ divided by $n$, in
decreasing order and padded with zeros. Then $V_n$ converges in
distribution in $\ell^1$ to the decreasing rearrangement of the spacings
that $N\sim\mathrm{Poisson}(\lambda_s)$ independent uniform points cut from
$[0,1]$. Given $N=k$, these spacings are $\mathrm{Dirichlet}(1,\dots,1)$ on
$k+1$ parts.
\item Consequently $L_n/n$ converges in distribution to the largest spacing
$M$. Its only atom is at $1$, and
$\lim_{\epsilon\downarrow0}\lim_{n\to\infty}\Pr(L_n/n>1-\epsilon)=\Pr(M=1)=e^{-\lambda_s}$.
\end{enumerate}
\end{theorem}

The fast labels last have half the intensity because a reflected pair is
indexed by its depth $a\le n/2$, and there are only about $n/2$ depths. Here
the clean cuts are those of the fast-first permutation $\sigma_1$, also
used to form the reflected pairs. Their probabilities near the ends can
be much larger than the bulk probability: at $1$,
$\Pr(\sigma_1(1)=1)=(1-e^{-d})/(1-e^{-nd})\sim d$.
This still tends to zero in the window. The uncounted endpoint cuts lie in
strips of at most $R$ labels at each end; the proof controls their possible
contribution by those strips' total mass.

Theorem~\ref{thm:window} is the positroid counterpart of the cycle window
at $\beta\asymp\sqrt n$, studied in~\cite{Window}. There, the limit law of the
macroscopic cycle lengths is not identified, and the evidence for a
universal law is numerical. Here, at the much larger scale
$\beta\asymp n/\log n$, the splitting events are renewal cuts. They do not
cluster, and the limit is the elementary Poisson spacing law.
With the fast labels last, Theorem~\ref{thm:joint} in
Section~\ref{sec:measure} extends Theorem~\ref{thm:window} to the crossing
graph of the measurement map. There, a second, independent Poisson family
of splits subdivides the positroid blocks.

\subsection{Proof of Theorem~\ref{thm:window}}
Write $p=p(d_n)$, and let $F_j$ denote the finite clean cut
$\sigma_1([1,j])=[1,j]$ of the fast-first permutation $\sigma_1$, so that
$\sigma=\sigma_1$ or $\sigma=\sigma_1\circ r$.

\emph{Scales.} From $np^s\to\rho$ we get $-s\log p=\log n+O(1)$, so
$d_n\to0$ by Proposition~\ref{prop:p}(iii), and then
$d_n\sim s\kappa/\log n$ by~\eqref{eq:kappa}. Hence $p\sim(\rho/n)^{1/s}$ and
$Rp\to0$. For $K$ large, Proposition~\ref{prop:p}(iv) gives
$0\le p_R-p\le pn^{-3}$, and Lemma~\ref{lem:local} gives $\Pr(G_R^c)\to0$. On
$G_R$ the finite cut $F_j$ coincides with the truncated cut $C_j^{[R]}$ for
$R\le j\le n-R$.

\emph{No clustering.} The proof of Lemma~\ref{lem:second} gives more than
the bound stated there. As $d\downarrow0$,
\[
\sum_{h\ge1}\bigl(u_h(d)-p(d)\bigr)\longrightarrow0 .
\]
Write $m=\lfloor d^{-1/2}\rfloor$, $H=\lceil d^{-3}\rceil$ and
$z=B_1\sqrt d\le1/2$. The terms with $h\le m$ sum to at most
$e^{1/2}z/(1-z)$. By monotonicity, those with $m<h\le H$ sum to at most
$He^{1/2}z^m$. By~\eqref{eq:uh}, those with $h>H$ sum to
$O(d^{-3}e^{-dH})$. All three tend to $0$. Hence
$\sum_{h\le2R}u_h(d_n)\le2Rp+o(1)=o(1)$.

\emph{The midpoint strip.} For $s=2$ we first show that, with probability
tending to one, no depth $n/2-2R<a<n/2$ carries a reflected pair, so that
it suffices to prove~(a) for the depths $R\le a\le n/2-2R$. Clean cuts of
$\sigma_1$ at $a$ and $n-a$ give $\sigma_1(I)=I$ for the central interval
$I=(a,n-a]$. Since $r(I)=I$, also $\sigma(I)=I$. There is at most one central
interval of each length $m=n-2a$, and $1\le m<4R$ in the strip. For each
fixed $m$ the probability tends to zero by Lemma~\ref{lem:interval}, by its
singleton bound for $m=1$ and its second part for $m\ge2$, since $d_n\to0$.
For $M<m<4R$, \eqref{eq:interval} bounds the total by
\[
A_0\sum_{m>M}e^{-\gamma m}+4RA_0e^{-\gamma w}.
\]
Since $d_n\sim2\kappa/\log n$, we have $w\ge c_w\log n$ eventually for some
$c_w>0$, so the second term is $O((\log n)^2n^{-\gamma c_w})\to0$. Letting
$M\to\infty$ proves the claim. The two point sets then agree with
probability tending to one.

\emph{Poisson approximation.} Let $Y_j=\one_{C_j^{[R]}}$ for $s=1$ and
$Y_a=\one_{C_a^{[R]}}\one_{C_{n-a}^{[R]}}$ for $s=2$, on the index set of the
theorem for $s=1$ and on the depths $R\le a\le n/2-2R$ for $s=2$. Each has mean $p_R^s\sim\rho/n$. For $s=2$, every left window lies in
$[1,n/2-R]$ and every right window lies in $[n/2+R+1,n]$, so the two factors
are independent. Variables more than $2R$ apart use disjoint clocks. At lag
$1\le h\le2R$, Lemma~\ref{lem:second} and the truncation bound give
$\E[Y_jY_{j+h}]\le(pu_h+2D_R)^s$. The Chen--Stein bound for point processes of
Arratia, Goldstein and Gordon~\cite[Theorem~2]{AGG} then has $b_3=0$,
$b_1\le n(4R+1)p_R^{2s}=O(R/n)$ and
$b_2\le2np^s\sum_{h\le2R}(u_h+2n^{-3})^s=o(1)$. So the vector $(Y_j)$ is
within $o(1)$ in total variation of independent Poisson variables of mean
$p_R^s$, one at each site. The same holds for the finite cut indicators on
$G_R$.

\emph{From sites to the line.} A Poisson count of mean $\sim\lambda_s$,
with its points placed at independent uniform sites of the grid, has
exactly this site law. Coupling the counts by their quantiles and the
locations through uniform variables moves each point by $O(R/n)$. This
gives~(a), including the separation statement, since distinct uniform
points are almost surely at positive distance.

\emph{From splitting events to components.} Suppose
$\max_i|\sigma_1(i)-i|\le R$, which holds on $G_R$, and suppose that an
invariant cyclic interval and its complement both have more than $4R$
points. Let $(a,b]$ be a linear side. The argument of Lemma~\ref{lem:large}
shows that $\sigma_1$ maps $[1,a]$ and $[b+1,n]$ onto themselves. Thus every
endpoint of $(a,b]$ in $[1,n-1]$ is a clean cut. With the fast labels last it
also gives $b=n-a$ and $2R<a<n/2-2R$, so the bipartition is one of the
counted reflected pairs.

Cut $[n]$ into slices at the counted splits. With the fast labels first the
slices are the stretches between consecutive counted cuts. With the fast
labels last they are the successive differences of the nested sets
$[1,a]\cup[n+1-a,n]$, followed by the centre. Their sizes divided by $n$ are
the spacings of the counted points. Each counted split makes a cyclic
interval invariant, so every block of $\Comp(\sigma)$ lies in one slice by
Lemma~\ref{lem:split}.

Let $T$ be the union of $U_{4R}$ and, for the fast labels first, the end
strips $[1,R]\cup[n-R+1,n]$. Two points of one slice outside $T$ cannot be
separated by an invariant cyclic interval. A small side would lie in
$U_{4R}$. A large side is cut off at counted splits, or at uncounted cuts
inside the end strips, and these do not separate them. So by
Lemma~\ref{lem:split} each slice contains one block covering all its
points outside $T$. Matching each slice to that block and padding with
zeros, then sorting both lists, which does not increase $\ell^1$ distance,
gives
\[
\|V_n-D_n\|_1\le 2|T|/n\qquad\text{on }G_R,
\]
where $D_n$ is the ranked list of slice proportions. Lemma~\ref{lem:short}
applies because $1/d_n\ge b_0\log n$, and gives $\E|U_{4R}|=o(n)$. The strips
have $2R=o(n)$ labels. Hence $\|V_n-D_n\|_1\to0$ in probability.

\emph{Conclusion.} Under the coupling of~(a), the ranked spacings move by at
most $2(N+1)$ times the $O(R/n)$ location error, which gives~(b). Given
$N=k$, the ordered uniforms have density $k!$ on the simplex, and the map to
spacings has Jacobian $1$. So the spacings are uniform on the simplex, that
is $\mathrm{Dirichlet}(1,\dots,1)$. For~(c), $|L_n/n-M|$ is at most the
$\ell^1$ distance. The spacings are all positive when $N\ge1$, so
$\Pr(M=1)=\Pr(N=0)=e^{-\lambda_s}$. The simplex laws have no atoms in
$(0,1)$, so the inner limit is taken at continuity points.
\qed

\section{The critical measurement map}\label{sec:measure}

Galashin~\cite{Galashin} attached to each bounded affine permutation a
critical variety in the Grassmannian and a measurement map onto it. In the
loopless case its fibres have a gauge symmetry, governed by a graph on the
labels. This section shows that along the temperature path the number of
gauge directions per label has a limit at the linear scale $\beta=dn$,
which is much later than the positroid thresholds. With the fast labels last
that limit is $p(d)^2$.

\subsection{The crossing graph}
Decorate every fixed point of $\sigma$ as a coloop. The bounded affine
permutation of $\sigma$ is then $f(i)=\sigma(i)$ if $\sigma(i)>i$ and
$f(i)=\sigma(i)+n$ if $\sigma(i)\le i$, so $f(i)>i$ for every $i$ and $f$ is
loopless. Place $2n$ points on a circle in the clockwise order
$1^-,1^+,2^-,2^+,\dots,n^-,n^+$. Label $i$ gets the chord from $i^+$ to
$\sigma(i)^-$. The \emph{crossing graph} $G_\sigma^\times$ has vertex set $[n]$,
with an edge between two labels whose chords cross. This is Galashin's graph
$G_f^\times$~\cite[Definition~1.5 and~(4.1)]{Galashin}, with vertices indexed
by sources rather than targets: the vertex relabeling is $i\mapsto\sigma(i)$.
Writing $\vartheta_p$ for Galashin's target-indexed angle, assign
$\alpha_i=\vartheta_{\sigma(i)}$ to source $i$; the measurement map in these
coordinates is $\alpha\mapsto\operatorname{Meas}_f
((\alpha_{\sigma^{-1}(p)})_{p=1}^n)$.
A fixed label has a chord between adjacent
points, so it is an isolated vertex. Let $c(\sigma)$ be the number of connected
components of $G_\sigma^\times$.

\begin{lemma}\label{lem:gauge}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every connected component of $G_\sigma^\times$ lies in a single block of
$\Comp(\sigma)$, so $c(\sigma)$ is at least the number of connected components of
the positroid of $\sigma$.
\item The measurement map of~\cite{Galashin} is invariant under a common shift
of the source-indexed angles $\alpha_i$ in any one component of
$G_\sigma^\times$. A slice of dimension
$n-c(\sigma)$ maps onto the totally positive part of the critical cell.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), Proposition~4.11(ii) of~\cite{Galashin} identifies the partition of
$[n]$ into components of $G_f^\times$ with the common refinement of two
noncrossing partitions. One of them is the partition of the positroid of $f$
into connected components. By Lemma~\ref{lem:N}, that partition is
$\Comp(\sigma)$. Each block of $\Comp(\sigma)$ is a union of cycles and
is therefore preserved by $\sigma$, so pulling the crossing components back
from targets to sources preserves the asserted refinement. Part~(ii), in the
coordinates $\alpha_i$, is~\cite[Proposition~4.2 and~(4.3)]{Galashin}.
\end{proof}

The companion paper~\cite{Loopless} gives a proof candidate that, in the
loopless case, the totally positive critical cell has dimension exactly
$n-c(\sigma)$, and that the component shifts span the kernel of the
differential. Granting it, $1-c(\sigma)/n$ is the normalized dimension of
the positive critical cell. Lemma~\ref{lem:gauge}(i) and the theorems below
do not depend on that identification.

The inequality in Lemma~\ref{lem:gauge}(i) is usually strict. Among the $5040$
permutations of $[7]$, only $1476$ have the same partition for both.

\subsection{Results}
Let $(E_i)_{i\in\Z}$ and $X_i=e^{di}E_i$ be as in Section~\ref{sec:cut}. Now
$d>0$ is arbitrary. For $i\in\Z$ the \emph{two-sided rank} is
\begin{equation}\label{eq:S}
S_d(i)=i+\#\{k>i:X_k<X_i\}-\#\{k<i:X_k>X_i\}.
\end{equation}
Draw the chord of label $i$ on the real line from $2i+1$ to $2S_d(i)$, and let
$H_d(i)$ be the component of $i$ in the graph of crossing chords.

\begin{theorem}\label{thm:gauge}
Fix $d>0$ and put $\beta_n=dn$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Fast labels first. $c(\sigma)/n\to g_{\rm first}(d)$ in probability, where
$S_d$ is almost surely a bijection of $\Z$, every $H_d(i)$ is finite, and
\[
g_{\rm first}(d)=\E\bigl[1/|H_d(0)|\bigr].
\]
\item Fast labels last. $c(\sigma)/n\to g_{\rm last}(d)=p(d)^2$ in probability.
\item Both profiles are continuous on $(0,\infty)$, tend to $0$ as
$d\downarrow0$ and to $1$ as $d\to\infty$, and satisfy
$0<p(d)^2<p(d)\le g_{\rm first}(d)$. The profile $g_{\rm last}$ is strictly
increasing. As $d\to\infty$,
\[
g_{\rm first}(d)=1-2e^{-3d}+O(e^{-4d}),
\]
so $g_{\rm first}$ is strictly increasing for all sufficiently large $d$.
\end{enumerate}
\end{theorem}

The gauge thus has its own scale. The positroid fragments at
$\beta\asymp n/\log n$, where $d\to0$ and both limit profiles tend to $0$.
The theorem fixes $d$, so it does not decide whether $c(\sigma)/n$ itself
tends to $0$ there; Theorem~\ref{thm:sublinear} below shows that it does. The gauge directions are a positive
fraction of $n$ at $\beta\asymp n$. The two arrangements also differ at this scale
by more than a constant. With the fast labels last, each boundary between
outside components needs a clean cut at both ends of $[1,n]$, and these two cuts
are asymptotically independent. Table~\ref{tab:gauge} compares simulations
with $p(d)^2$.

\begin{table}[tbp]
\centering
\begin{tabular}{lrrrr}
\toprule
& $n$ & $d=0.3$ & $1$ & $3$\\
\midrule
fast labels first & 500 & 0.32 & 0.90 & 1.00\\
 & 1\,000 & 0.29 & 0.90 & 1.00\\
 & 2\,000 & 0.30 & 0.90 & 1.00\\
\midrule
fast labels last & 500 & 0.009 & 0.38 & 0.91\\
 & 1\,000 & 0.006 & 0.37 & 0.91\\
 & 2\,000 & 0.006 & 0.33 & 0.90\\
\midrule
$p(d)^2$ & & 0.004 & 0.345 & 0.903\\
\bottomrule
\end{tabular}
\caption{Mean of $c(\sigma)/n$ over three samples at $\beta=dn$, and $p(d)^2$
from~\eqref{eq:p} by quadrature. At $d=0.3$ the finite-$n$ values approach
$p(d)^2$ slowly.}
\label{tab:gauge}
\end{table}

\subsection{Two-sided ranks}
The bounds of Section~\ref{sec:cut} that we need hold for every $d>0$. For $i<k$,
$\Pr(X_i>X_k)=q^{k-i}/(1+q^{k-i})\le q^{k-i}$. Hence the truncated cut
$C_j^{[R]}$ differs from $C_j$ with probability at most $D_R(d)=\sum_{h>R}hq^h$,
and the finite cut at $j$ lies between them when the window fits in $[1,n]$.
In particular $0<p(d)<1$, since the product in~\eqref{eq:p} is positive and
$X_0<X_1$ is necessary. A bounded function of the clocks in a window of radius
$R$ has a law of large numbers over consecutive sites, with variance $O(R/N)$
over $N$ sites. Applied to $C_j^{[R]}$ and letting $R\to\infty$, it shows that
the frequency of clean cuts on either side of any site converges to $p(d)$.
Hence, almost surely, there are infinitely many clean cuts on both sides of
every site.

Both counts in~\eqref{eq:S} are almost surely finite, since their expected sum
is at most $2\sum_{h\ge1}q^h$. If $a<b$ are clean cuts then every inversion
counted in~\eqref{eq:S} for $a<i\le b$ is internal to $[a+1,b]$. So $S_d(i)$ is
$a$ plus the ordinary rank of $X_i$ among $X_{a+1},\dots,X_b$. Thus $S_d$ is a
bijection, which agrees between consecutive clean cuts with the finite ranks.
For the same reason, on the real line a clean cut separates the chords on its
two sides, so every component $H_d(i)$ is finite.

\subsection{Proof of Theorem~\ref{thm:gauge}(a)}
Up to a common factor the clocks of labels $1,\dots,n$ are $X_1,\dots,X_n$, and
$\sigma(i)$ is the rank of $X_i$ among them. Write
$c(\sigma)/n=\frac1n\sum_{i=1}^n1/|H^{(n)}(i)|$, where $H^{(n)}(i)$ is the
component of $i$ in $G_\sigma^\times$. Fix $R$ and $R<i\le n-R$. Let $\Phi_i$
be the reciprocal size of the component of $i$ in the crossing graph built
from the clocks $X_{i-R},\dots,X_{i+R}$ alone, ranked in that window with
offset $i-R-1$. On the event that there are clean cuts at some
$a\in[i-R,i-1]$ and some $b\in[i,i+R-1]$, the two-sided ranks, the ranks in
$[1,n]$ and the ranks in the window all agree on $[a+1,b]$. The arc
containing the endpoints of labels $a+1,\dots,b$ then contains no other
endpoint in any of the three pictures. On the circle and on the line, crossing
inside such an arc is the same relation. So on this event $\Phi_i$ equals
both $1/|H^{(n)}(i)|$ and $1/|H_d(i)|$. Let $\epsilon_R(d)$ be the probability
that the event fails. It does not depend on $i$, and it tends to $0$ as
$R\to\infty$. The window variables $\Phi_i$ have variance of the average
$O(R/n)$ and mean within $\epsilon_R(d)$ of $g_{\rm first}(d)$. The average of
$\Phi_i$ differs from $c(\sigma)/n$ in mean absolute value by at most
$\epsilon_R(d)+2R/n$. Chebyshev's and Markov's inequalities, with $n\to\infty$
and then $R\to\infty$, give the claim.

\subsection{Proof of Theorem~\ref{thm:gauge}(b)}
Now $\sigma=\sigma_1\circ r$, where $\sigma_1$ is the fast-first permutation and
$r(i)=n+1-i$, and $m=\lfloor n/2\rfloor$. Write $C_{n,j}$ for the finite clean cut
$\sigma_1([1,j])=[1,j]$, with $C_{n,0}=C_{n,n}$ the sure event. Suppose
$C_{n,a}$ and $C_{n,n-a}$ both hold for some $0\le a\le m$. The central interval
$[a+1,n-a]$ is invariant under $\sigma_1$ and $r$, so its chords stay inside an
arc with no outside endpoints. The other chords join the two rows of labels
$1,\dots,a$ and $n+1-a,\dots,n$. Read each row by depth, meaning distance from
the end of $[1,n]$. At each depth the left row has a target point and then a
source point, and the right row has a source point and then a target point.
Two outside chords cross exactly when they appear in different orders along
the two rows.

In any matching between two ordered rows, consider the graph joining pairs
that appear in different orders. Its components are intervals of the first
row. Indeed, if positions $i<k$ of the first row are joined, then any
$i<j<k$ is joined to $i$ or to $k$. Moreover a component ends after
position $k$ exactly when the first $k$ points of the two rows carry the
same chords. So the number of outside components is the number of such
\emph{prefix matches}.

Let $A=\sigma_1|_{[1,a]}$ and $B=(r\circ\sigma_1\circ r)|_{[1,a]}$, permutations
of the depths $[1,a]$. After $2j$ points each row contains every point of depth
at most $j$, so a prefix match there means a cut of $A$ at $j$ and a cut of
$B$ at $j$. After $2j-1$ points it means a cut of $A$ at $j$ and of $B$ at
$j-1$. A cut of $B$ at depth $u$ is a clean cut of $\sigma_1$ at $n-u$. So the
outside component count is
\begin{equation}\label{eq:D}
\sum_{j=1}^a\bigl(D^0_{n,j}+D^1_{n,j}\bigr),\qquad
D^h_{n,j}=\one_{C_{n,j}}\one_{C_{n,n-j+h}}\quad(h=0,1).
\end{equation}

For an interval $J_n$ of depths with $|J_n|/n\to\ell>0$ and either $h$,
$\frac1n\sum_{j\in J_n}D^h_{n,j}\to\ell\,p(d)^2$ in probability. To see this,
replace each cut by its truncation at radius $R$. Away from $O(R)$ depths near
the ends and the centre, this changes each term by at most $2D_R(d)$ in mean,
and the two windows are disjoint, so the truncated product has mean
$p_R(d)^2$. The two window centres move in opposite directions as $j$ grows,
so each term depends on at most $O(R)$ others, and the variance of the average
is $O(R/n)$. Let $R\to\infty$ after $n\to\infty$.

Now let $a$ be the largest depth in $[0,m]$ with $C_{n,a}$ and $C_{n,n-a}$. By
the last paragraph with $h=0$ and $J_n$ the last $\lfloor\eta n\rfloor$
depths, $m-a<\eta n$ with probability tending to one, for every $\eta>0$.
The central interval contributes at most $n-2a$ components. Extending the sum
in~\eqref{eq:D} to depth $m$ changes it by at most $2(m-a)$. Hence
$c(\sigma)/n\to p(d)^2$ in probability.

\subsection{Proof of Theorem~\ref{thm:gauge}(c)}
Couple all $d$ through the same $E_i$. For $i<k$, the order $X_i<X_k$ means
$E_i/E_k<e^{d(k-i)}$, so it persists as $d$ grows. Clean cuts therefore
persist.

\emph{The clean-cut probability.} The window probabilities are continuous in
$d$, and $D_R(d)\to0$ uniformly on $[d_0,\infty)$ for each $d_0>0$, so $p$ is
continuous. For $d_1<d_2$, the event $e^{d_1}<E_0/E_1<e^{d_2}$, with all
clocks left of $0$ below and all clocks right of $1$ above $X_0,X_1$ at $d_2$,
has positive probability. On it $C_0$ fails at $d_1$ and holds at $d_2$, so
$p$ is strictly increasing. Since $\Pr(X_i>X_k)\le e^{-d(k-i)}$, the cut fails
with probability at most $\sum_{h\ge1}he^{-dh}\to0$ as $d\to\infty$. As
$d\downarrow0$, $C_0$ requires the independent pairs $(-k,k+1)$, $0\le k<K$,
to be in order, which has probability tending to $2^{-K}$. Hence $p(d)\to1$
as $d\to\infty$ and $p(d)\to0$ as $d\downarrow0$. All of this transfers to
$g_{\rm last}=p^2$.

\emph{The comparison.} In a finite sample, the $k$ clean cuts of $\sigma_1$ at
$0<j<n$ split $[1,n]$ into $k+1$ intervals whose chords do not cross between
intervals. Each interval contributes at least one component, so
$c(\sigma)\ge k+1$. Dividing by $n$ and using part~(a) and the
law of large numbers for cuts gives $g_{\rm first}\ge p$. So
$g_{\rm first}(d)\to1$ as $d\to\infty$.

\emph{Continuity of $g_{\rm first}$ at $d$.} Clean cuts at $d/2$ bracketing $0$
persist for $d'\ge d/2$. Inside the bracket the order of the finitely many
clocks is constant near $d$, since there are almost surely no ties at $d$.
So $1/|H_{d'}(0)|$ is locally constant in $d'$, and bounded convergence gives
continuity.

\emph{The limit of $g_{\rm first}$ as $d\downarrow0$.} Put $\xi_i=\log E_i$,
with mean $\mu$ and a positive density, and $Y_i=\xi_i-\mu$. Given $\xi_i=x$,
the two counts in~\eqref{eq:S} are sums of independent indicators with
probabilities $F(x-dh)$ and $1-F(x+dh)$, $h\ge1$, where $F$ is the distribution
function of $\xi_i$. Comparing $d$ times these sums with integrals, and
bounding the conditional variance by $O_x(d)$, gives
$d(S_d(i)-i)\to\int_{-\infty}^xF-\int_x^\infty(1-F)=x-\mu$. So
$d(S_d(i)-i)\to Y_i$ in probability, jointly for finitely many $i$. Suppose $Y_0>0$. A label $i<0$
with $0<Y_i<Y_0$ has, with probability tending to one, the endpoint order
$2i+1<1<2S_d(i)<2S_d(0)$, so its chord crosses that of $0$. Suppose instead
$Y_0<0$. A label $i>0$ with $Y_0<Y_i<0$ crosses it by the mirror argument.
Given $Y_0\ne0$, the labels on the relevant side are eligible independently,
each with the same positive probability. So for every $K$ the root has degree
at least $K$ with probability tending to one. Hence
$\limsup_{d\downarrow0}g_{\rm first}(d)\le1/(K+1)$ for every $K$.

\emph{Large $d$.} Write $q=e^{-d}$. In the exponential race, a finishing word
$w$ on a window of $M$ labels has probability $\prod_s q^{w_s-m_s}/Z_s$, where
$m_s$ is the smallest label not yet finished at step $s$ and $Z_s$ is a
normalizer of the form $1+O(q)$. This is a power series in $q$ whose lowest
order is $J(w)=\sum_s(w_s-m_s)$. Let $F_N(q)$ be the expected reciprocal root
component size computed from the clocks in $[-N,N]$. For $0<r<1/2$ each
normalizer is $1+U$ with $\|U\|_r\le r/(1-r)$ in the coefficient norm defined
next, which is submultiplicative. Words that change the root weight between
$F_N$ and $F_{N+1}$ have no clean cut on one side of the root in $[-N,N]$. A
cut at $j$ fails exactly when some step has $m_s\le j<w_s$, so the intervals
$[m_s,w_s)$ cover the $N$ cut sites on that side, and $J(w)\ge N$; and $J(w)\ge\operatorname{inv}(w)$, since at step $s$ at most
$w_s-m_s$ unfinished labels are smaller than $w_s$.
For $\|u\|_r=\sum_k|u_k|r^k$, the reciprocal of each normalizer has
norm at most $L_r=(1-r)/(1-2r)$ for $0<r<1/2$. A word on the larger
window, of size $M=2N+3$, therefore has probability-series norm at most
$L_r^M r^{J(w)}$. Since $J(w)\ge N$ for a contributing word and
$J(w)\ge\operatorname{inv}(w)$, the inversion generating function gives
\[
\|F_{N+1}-F_N\|_r
 \le r^{N/2}\left(\frac{L_r}{1-\sqrt r}\right)^{2N+3},
\qquad
\sum_{w\in S_M}(\sqrt r)^{\operatorname{inv}(w)}
 \le (1-\sqrt r)^{-M}.
\]
At $r=1/64$ the ratio in this geometric bound is $162/961<1$.
Thus the series
\[
 F_0(q)+\sum_{N\ge0}\bigl(F_{N+1}(q)-F_N(q)\bigr),\qquad F_0(q)=1,
\]
converges in the coefficient norm. By the bracketing argument its value is
$g_{\rm first}(-\log q)$ for $0<q<r$. Hence
$q\mapsto g_{\rm first}(-\log q)$ has a convergent power-series extension
near $q=0$.

To read off its first terms, note that a word with $J(w)\le3$ splits at its
clean cuts into blocks. Each block is an identity, an adjacent swap, a forward
cyclic shift, a reversal of three labels, or the finishing subword
$(i+1,i+2,i)$. Only the last has crossing chords. The shifts have cyclically adjacent
endpoints on the block's boundary, and the three-label reversal nests its
chords. The last block has rank map $(3,1,2)$ on
$[i,i+2]$, and its crossing graph is a triangle. Each of the three
placements of this triangle containing the root has probability $q^3+O(q^4)$
and root weight $1/3$. Every other word with $J(w)\le3$ has root weight $1$.
Hence $g_{\rm first}=1-3\cdot\tfrac23q^3+O(q^4)=1-2q^3+O(q^4)$. Its
derivative in $d$ is $6q^3+O(q^4)>0$ for large $d$.
\qed

\begin{remark}
We do not know whether $g_{\rm first}$ is increasing for all $d>0$. Clean cuts
persist as $d$ grows, but the crossing graph inside a bracket need not shrink.
For log-noises near $(2.3,1,0)$ on three labels, the finishing word at $d=0.9$
is $(3,2,1)$, with three isolated chords. At $d=1.1$ it is $(2,3,1)$, whose
crossing graph is a triangle. Monotonicity of the expectation is a separate
question.
\end{remark}

\subsection{Sublinear temperatures}
Theorem~\ref{thm:gauge} takes $d$ fixed. The density of components also
vanishes when $d_n\to0$ at any rate.

\begin{theorem}\label{thm:sublinear}
For either arrangement, if $\beta_n=o(n)$, then
$c(\sigma)/n\to0$ in $L^1$.
\end{theorem}

\begin{proof}
Put $a_n=\sup_{i,k}\Pr(\sigma(i)=k)$. Lemma~\ref{lem:interval} gives
$a_n\to0$ along positive $d_n=\beta_n/n\to0$, since its window length
$w$ tends to infinity. When $d_n=0$, $a_n=1/n$.

Fix $K$ and a block of $K$ consecutive labels starting at $i$. Equalize
its $K$ clock rates to their minimum $\lambda_*$. Leave the other clocks
unchanged. The exponential laws of rates $\lambda\ge\lambda_*$ and
$\lambda_*$ have total variation distance at most $1-\lambda_*/\lambda$
by integrating the difference of their densities. Coupling the block
clocks and keeping the other clocks common gives total variation distance
at most $K(1-e^{-(K-1)d_n})=o(1)$ for the full rank maps, uniformly in $i$.

With probability $1-o(1)$ the block has no target in itself, by the
bound $K^2a_n$ and the coupling. Conditional on this event under the
equalized law, exchangeability makes the target order uniform on the
complementary arc. The first source chord crosses exactly the block
chords whose targets follow its own on that arc, by endpoint alternation
in \S\ref{sec:measure}. It therefore crosses a uniform number in
$\{0,\ldots,K-1\}$ of the other $K-1$ chords. If $H(i)$ is its full
component, $\E[1/|H(i)|]\le K^{-1}\sum_{s=1}^K s^{-1}+o(1)$.
The $K-1$ source positions without a full block contribute at most
$(K-1)/n$ to the average. Since $c(\sigma)=\sum_i|H(i)|^{-1}$, taking
$n\to\infty$ and then $K\to\infty$ proves the claim.
\end{proof}

In the window with the fast labels last, the reflected pairs of
Theorem~\ref{thm:window} are the even prefix matches $D^0_{n,j}$
of~\eqref{eq:D}. The odd matches $D^1_{n,j}$ split crossing components
without splitting positroid components. Both kinds of split have a joint
Poisson limit, so the crossing partition is a random refinement of the
positroid partition.

\begin{theorem}\label{thm:joint}
Take the fast labels last, and suppose $np(d_n)^2\to\rho\in(0,\infty)$. Let
$R=\lceil K(\log n)^2\rceil$ for sufficiently large fixed $K$.
On the depths $R\le j<n/2$ of Theorem~\ref{thm:window}, put a point of colour $h$ at $2j/n$
if $D^h_{n,j}=1$, as in~\eqref{eq:D}. The two processes converge jointly
to independent Poisson processes $\Pi_0,\Pi_1$ of intensity $\rho/2$
on $[0,1]$. Jointly with these processes, the ranked positroid and
crossing-graph component proportions converge in distribution in $\ell^1$ to the ranked
spacings of $\Pi_0$ and $\Pi_0\cup\Pi_1$, respectively.
Conditional on $\Pi_0$, each of its spacings of length $x$ is subdivided
independently by a Poisson$(\rho x/2)$ number of uniform points.
Also $c(\sigma)=O_{\Pr}((\log n)^2)$.
\end{theorem}

\begin{proof}
Write $p=p(d_n)$, $m=\lfloor n/2\rfloor$, and $b=m-2R$.
The scales and no-clustering estimates in the proof of
Theorem~\ref{thm:window} give
$p_R-p\le pn^{-3}$, $\Pr(G_R^c)=o(1)$, and
$\sum_{\ell=1}^{2R+1}u_\ell=o(1)$. Work first on $R<j\le b$ so that both
truncation windows lie in $[n]$ for either colour. The omitted depth $R$
carries a mark with probability at most $p_R$. Each depth $b<j\le m$ also
has probability at most $p_R$ of carrying a mark, since either mark
requires the finite cut at $j$. Thus the depths $b<j<n/2$ carry a mark
with probability at most $2Rp_R=o(1)$.

Let $Y_{j,h}=\one_{C_j^{[R]}}\one_{C_{n-j+h}^{[R]}}$. The left windows
are disjoint from all right windows, so $\E Y_{j,h}=p_R^2\sim\rho/n$.
Use the neighbourhood $|k-j|\le2R$ with both marks. The union of
windows outside the neighbourhood is disjoint from both windows of
$(j,h)$. Write $v_\ell=\Pr(C_i^{[R]}\cap C_{i+\ell}^{[R]})$.
Then $v_0=p_R$, $v_\ell\le p_R$, and for $\ell\ge1$,
$v_\ell\le p(u_\ell+2n^{-3})$ by~\eqref{eq:trunc}
and~\eqref{eq:pair}. The joint probability at distinct marked sites is
$v_{|k-j|}v_{|k-j+h-h'|}$. If one lag is zero the other is one,
so their contribution per pair is $p_Rv_1$. For each positive left
lag there are at most four other sites per neighbourhood and the joint
probability is bounded by $p_Rv_{|k-j|}$. The process bound of
Arratia, Goldstein and Gordon~\cite[Theorem~2]{AGG} has $b_3=0$,
$b_1=O(R/n)$ and
$b_2=O(np_Rp)\bigl(u_1+\sum_{\ell=1}^{2R}u_\ell+O(Rn^{-3})\bigr)=o(1)$.
On $G_R$ the truncated and finite marks agree on this grid.
The independent site Poisson variables have total mean tending to
$\rho/2$ per colour. Coupling each colour's Poisson total and rounding
independent uniform locations to the grid as in
Theorem~\ref{thm:window} gives the joint point-process limit.

For the crossing partition, use the two rows of \S\ref{sec:measure},
read inward from the two ends, and retain all chords between the
two halves. On $G_R$, displacement of $\sigma_1$ and its inverse
is at most $R$. Thus every endpoint up to depth $b$ on either side
is retained. For example a left source at depth $i$ has target
$\sigma_1(n+1-i)\ge n+1-b-R\ge n-m+1$. For a left target, its source
is $r(\sigma_1^{-1}(i))$ and satisfies the same bound. The right row is
symmetric. The induced graph of retained chords is the inversion graph
of the two orders, whose consecutive components end exactly at prefix
matches, as in the proof of Theorem~\ref{thm:gauge}(b). At rank $2j-h$
the left prefix has $j$ targets and $j-h$ sources and the right prefix
has $j$ sources and $j-h$ targets. Matching the right sources to the
left targets gives $C_{n,j}$. Matching the left sources to the right
targets gives $C_{n,n-j+h}$, by preservation of the suffix of size
$j-h$. This gives~\eqref{eq:D} at each eligible rank.

At any matched rank, the two physical prefixes form a single cyclic
arc at the outer seam. All its endpoints are paired within it, so no
outside chord can cross an inside chord, including when the outside
chord was discarded from the two-row graph. Hence the full partition
refines the slices between the counted matches. In each slice the
retained chords of ranks $2R-1$ through $2b$ lie in one component, since
no missed prefix match lies between two such ranks in a slice.
There are at most $6R$ other chords. Match each slice to its component
containing these retained chords, or to any component if the slice has
none. The ranked size vectors differ in $\ell^1$ by at most $12R/n$.
The number of crossing components is at most one plus the two marked
counts plus $6R$, by charging every unchosen component to an exceptional
chord. This proves the stated count bound.

The slice proportions are spacings at $(2j-h)/n$, within $1/n$ per mark
of the point-process coordinates. On the same permutation, the final
comparison in the proof of Theorem~\ref{thm:window} puts the positroid
sizes within $o_{\Pr}(1)$ in $\ell^1$ of the colour-0 spacings.
The grid coupling for both colours matches the counts with probability
tending to one and moves points by $O(R/n)$. Spacings then differ in
$\ell^1$ by at most twice this error times one plus the number of points.
Sorting is a contraction for the matched sizes. This gives the joint
component limit. Independence of $\Pi_1$ gives the conditional
subdivision law.
\end{proof}

\section{Open problems}\label{sec:open}

Theorem~\ref{thm:window} describes the window when $np(d_n)^s$ converges.
Positroid statistics other than the components are open along the path. The rank of the positroid counts anti-excedances together with the
contribution from the chosen fixed-point decorations. Its full temperature
path therefore requires fixed-point information as well as the excedance
limits of~\cite{TV}. The dimension of the positroid cell and the shape of its
Le-diagram are not treated here. For the measurement map, two questions remain.
Is $g_{\rm first}$ increasing on all of $(0,\infty)$? And how exactly does
$c(\sigma)$ grow when $\beta=o(n)$? Theorem~\ref{thm:sublinear} gives
$c(\sigma)=o(n)$, and in the window with the fast labels last
Theorem~\ref{thm:joint} gives $c(\sigma)=O_{\Pr}((\log n)^2)$. The window with
the fast labels first, and the true order in between, are open.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model
audits, each system checking work produced by the other. The author designed and directed the research
program. \par
Finite checks exercised the interval reduction, the chord conventions and the prefix-match count. These
checks and the simulations enter no proof. None of the results is formalized. \par
The decision to circulate this note, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this note should
be treated as established until that review has occurred.

\end{document}